\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,fancyvrb}
\usepackage[T1]{fontenc}
\usepackage{newunicodechar}
\usepackage[title]{appendix}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{≠}{\ensuremath{\ne}}
\newunicodechar{≤}{\ensuremath{\le}}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Beyond two products: Newton-polygon bounds free of the term count for sums of products with collinear factors},pdfauthor={Peter Graham}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\theoremstyle{definition}

\newtheorem{example}[lemma]{Example}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\DeclareMathOperator{\Newt}{Newt}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\conv}{conv}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\br}[2]{[#1,#2]}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\title{Beyond two products: Newton-polygon bounds free of the term count for sums of products with collinear factors}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{November 30, 2026\\[2pt] \small Zenodo archive: \url{https://doi.org/10.5281/zenodo.24668007}\\
\small Lean development: \url{https://github.com/6/clank-lab/tree/collinear-newton-many-products-v1/results/collinear-newton-many-products/lean}}
\begin{document}
\maketitle
\begin{abstract}
Suppose each factor's exponents lie on a line. Over every field, the
Newton polygon (the convex hull of the exponents of its nonzero terms)
of a sum of $k$ products of $m$ such bivariate Laurent polynomials has
at most $V(k,m)$ vertices, however many terms the factors have. The
author's earlier bounds cover two products, or factors in two fixed
directions. For arbitrary factors with at most $t$ terms, Koiran,
Portier, Tavenas and Thomassé conjectured a bound polynomial in $k$, $m$
and $t$ and proved one growing with $t$; for such factors, even some
bounds superexponential in $m$ would rule out polynomial-size circuits
for the permanent. For $k\ge3$ our explicit formula for $V(k,m)$ is at
least a tower of height $km$. Koiran, Portier and Tavenas bound the
distinct real zeros on an interval of a nontrivial linear combination of
analytic functions via successive Wronskians of its summands; we
eliminate products one at a time, shifting instead of differentiating.
Lean proves a bound in $k$ and $m$ exists for exponent pairs uniquely
minimizing an integer linear functional, which a short lemma identifies
with the vertices; the formula is proved by hand.

This work has not yet been reviewed by experts. The proofs, the Lean
formalization and the text were produced by AI models (from OpenAI and
Anthropic), working under the author's direction.
\end{abstract}
\medskip


\section{Introduction}

\subsection{Main results}
Let $K$ be a field and $L_K=K[x^{\pm1},y^{\pm1}]$ the Laurent
polynomials; write $X^p=x^{p_1}y^{p_2}$ for $p\in\Z^2$. The support $\supp
f$ of $f=\sum_pc_pX^p$ is the set of $p$ with $c_p\ne0$, and
$\Newt(f)=\conv(\supp f)\subset\R^2$. A Laurent polynomial $f$ is
\emph{collinear} if $\supp f\subseteq a+\Z d$ for some $a,d\in\Z^2$;
monomials, $0$, binomials and $3+x^2y-x^6y^3$ are examples. In the
bound below, $W(k,s)$ bounds the number of vertices when the factors of
all $k$ products use at most $s$ directions (Theorem~\ref{thm:dir}); the
$km$ factors use at most $km$ directions, and $N_j$ bounds the number of
products in the $j$-th polynomial used to eliminate a product
(Lemma~\ref{lem:chain}).

\begin{theorem}\label{thm:main}
Let $k,m\ge0$ and let $f_{ij}\in L_K$, for $1\le i\le k$ and $1\le j\le
m$, be collinear. Then $\Newt\bigl(\sum_{i=1}^k\prod_{j=1}^mf_{ij}\bigr)$
has at most $V(k,m)=W(k,km)$ vertices, where $N_1=1$, $N_{j+1}=2N_j^2$,
\[
W(k,0)=k\quad\text{and}\quad W(k,s)=k\Bigl(2+\sum_{j=1}^{k}W(N_j,s-1)\Bigr)
\ \text{for } s\ge1.
\]
\end{theorem}

The bound depends on $k$ and $m$ only, not on the field, the degrees, the
numbers of terms or the coefficients. The zero polynomial has no
vertices, a nonzero monomial one; empty products are $1$ and empty sums
$0$, and padding with the factor $1$ covers products of unequal length.
Theorem~\ref{thm:main} follows from a version in which all factors of all
$k$ products are drawn from the same $s$ directions and each product may
have any number of factors. A vector of $\Z^2$ is \emph{primitive} if it
is nonzero and its coordinates are coprime. For a set $D$ of primitive
vectors, a \emph{$D$-factor} is a Laurent polynomial over a field that is
$0$, a monomial, or supported on a line parallel to some $d\in D$, that
is, in $a+\Z d$ for some $a$.

\begin{theorem}\label{thm:dir}
Let $D\subset\Z^2$ be a set of $s$ primitive vectors, and let
$P_1,\dots,P_k\in L_K$ each be a product of finitely many $D$-factors.
Then $\Newt(P_1+\dots+P_k)$ has at most $W(k,s)$ vertices.
\end{theorem}

For one product, $W(1,s)=2s+1$; for $s\ge1$, a product of $s$ binomials
in pairwise non-parallel directions has $2s$ vertices. For $k\ge3$ the
bound $W(k,km)$ of Theorem~\ref{thm:main} grows very fast: it is at least
a tower of exponentials of height $km$ (Remark~\ref{rem:tower}).

The closest earlier results are these. For $m\ge2$ the bound
$O(kt^{2m/3})$ of Koiran, Portier, Tavenas and
Thomassé~\cite[Theorem~6]{KPTT} for factors with at most $t$ terms,
restated in Tavenas's 2014 thesis~\cite{Tavenas}, grows with $t$. For
collinear factors the earlier paper~\cite{G} proves bounds free of $t$ in
two cases. The Newton polygon of the sum of two products, each with at
most $m$ collinear factors, has at most $60m+2$
vertices~\cite[Theorem~B]{G}, an order in $m$ that is best
possible~\cite[Section~1.1]{G}. If every factor is parallel to one of two
fixed independent directions, a sum of $k$ products with any numbers of
factors has at most $4k$ vertices, which is
sharp~\cite[Theorem~C and Proposition~4.2]{G}. Theorem~\ref{thm:main}
covers every $k$ and every set of directions. Its bound is not polynomial,
and we do not know a bound polynomial in $k$, uniformly in the numbers of
factors and terms, even when all factors use three fixed directions. Lean
checks the existence of a bound depending only on $k$ and $m$, with a
different explicit witness (Section~\ref{sec:lean}).

\subsection{Background}
In this subsection $K$ is a field of characteristic zero, as
in~\cite[Section~2]{KPTT}; Theorems~\ref{thm:main} and~\ref{thm:dir} hold
over every field. Koiran, Portier, Tavenas and
Thomassé~\cite[Conjecture~1]{KPTT} conjectured that there is a polynomial
$p$ such that for every $f=\sum_{i=1}^k\prod_{j=1}^mf_{ij}$ in $K[X,Y]$
whose factors have at most $t$ monomials, $\Newt(f)$ has at most $p(kmt)$
edges: the \emph{$\tau$-conjecture for Newton polygons}. A polygon has at
most as many edges as vertices, so Theorem~\ref{thm:main} bounds the edges
of $\Newt(f)$ for such polynomials whenever each factor $f_{ij}$ has
collinear support. By~\cite[Theorem~1]{KPTT}, if for some constant $c<2$
every such $f$ over $K$ with $kmt$ sufficiently large has at most
$2^{(m+\log kt)^c}$ edges, then the permanent has no polynomial-size
arithmetic circuits over $K$. Theorem~\ref{thm:main} does not meet this
hypothesis: it covers only collinear factors, and its bound is a tower in
$km$. As the permanent lies in Valiant's class VNP, the Newton-polygon
conjecture over $K$ implies VP${}\ne{}$VNP over $K$. In November 2026
AI-assisted groups at Anthropic~\cite{AnthropicVP} and
OpenAI~\cite{OpenAIVP} posted unrefereed, Lean-checked proofs of
VP${}\ne{}$VNP. These do not settle the Newton-polygon conjecture: we know
of no proof that VP${}\ne{}$VNP implies it, and as far as we know it is
open. It is related to the $\tau$-conjecture of Shub and
Smale~\cite{SS} (Smale's fourth problem~\cite{Smale}) and to Koiran's real
$\tau$-conjecture~\cite[Conjecture~3]{Koiran11}, which implies the
Newton-polygon conjecture for real and complex polynomials
(Hrubeš~\cite[Proposition~4 and its proof]{Hrubes}).

For $k,m,t\ge1$, without cancellation, $\Newt(f)$ has at most $kmt$
vertices~\cite[Section~2]{KPTT}, and Hrubeš and Yehudayoff derive the
bound $kmt$ for factors with nonnegative real coefficients from their
lower bound for monotone formulas~\cite[Theorems~1.1 and~5.4 and
Remark~7.1]{HY}; for $m=0$ the sum is $k\cdot1$, with at most one vertex.
Say that a finite set is in convex position if each of its points is a
vertex of its convex hull. For $fg+1$ with $f,g\ne0$, Aufort's internship
report, supervised by Koiran, proves the bound $|\supp f|+17|\supp g|$
when $\supp f$ is in convex position~\cite[Théorème~13]{Aufort}. Koiran's
2025 lecture reports an unpublished $O(t)$ bound of Karthik~C.S.\ and
Aufort when both supports are in convex position~\cite[slide ``What if
Mon(f), Mon(g) are in convex position?'']{Koiran25}. Those results assume
convex position for one or both supports in $fg+1$; Theorem~\ref{thm:main}
assumes that the support of each factor lies on a line. Koiran,
Portier and Rojas~\cite[Corollary~1.5]{KPR}, and in concurrent unrefereed
notes Tulsyan~\cite{Tulsyan,TulsyanReview}, bound the distinct root
valuations of sums of two products of univariate polynomials, a related
count (Appendix~\ref{app:background}). The lecture asks ``How to take
better care of cancellations?''~\cite{Koiran25}.

\subsection{The idea of the proof}
Let $F=P_1+\dots+P_k$. Adding one exponent pair from each factor of $P_i$
gives the possible exponents of $P_i$, a Minkowski sum, and $\supp F$ lies
in the union of these $k$ sums; cancellation can remove points and leave
others as new vertices. The grids of Koiran et
al.~\cite[Proposition~1]{KPTT}, which arose from a discussion with Mark
Braverman and were improved by an anonymous referee~\cite[Acknowledgments]{KPTT},
are such sums for collinear factors: even with a fixed number of
factors, they contain arbitrarily large sets in convex position as the
number of terms grows (Appendix~\ref{app:background}). So this inclusion
cannot give a bound free of the number of terms; the coefficients decide
which points survive cancellation, and we use them. The method of~\cite{G}
compares the lowest terms of two products; with three or more products we
eliminate them one at a time.

The elimination adapts the Wronskian method of Koiran, Portier and
Tavenas, who bound the number of distinct real zeros on an interval of a
linear combination of analytic functions, with coefficients not all zero,
in terms of the zeros there of the successive Wronskians of its
summands~\cite[Theorem~8, (3)]{KPT}; Voorhoeve and van der
Poorten~\cite{VvdP} had proved a version counting
multiplicities~\cite[Theorem~21]{KPT}. We use a shift in place of the
derivative and a two-by-two determinant in place of the Wronskian, and
eliminate one product at a time. In concurrent notes, Tulsyan removes the
last summand of a sum of products by dividing by it and differentiating;
the two-product bound is checked in an accompanying note, and the
iteration for more products is a sketch, in a valuation setting where the
bounds depend on $t$ (Appendix~\ref{app:background}).

Fix a direction $z$ of the factors. A factor parallel to $z$ is a monomial
times a Laurent polynomial in $X^z$; multiplying the latter into $\beta_i$,
and the monomials into $G_i$ with the other factors, writes
$F=\sum_i\beta_iG_i$, where $\beta_i$ is a Laurent polynomial in $X^z$ and
the factors of $G_i$ use the other directions. Let $q$ be an
indeterminate. The shift $S$ multiplies each monomial $X^p$ by
$q^{\det(z,p)}$ and so fixes every $\beta_i$. The bracket
$\br gh=gS(h)-hS(g)$ is the determinant with rows $(g,h)$ and
$(S(g),S(h))$, a two-row Casoratian. As $\br{G_1}{G_1}=0$,
$\br{G_1}F=\sum_{i\ge2}\beta_i\br{G_1}{G_i}$: one summand is gone, and
after at most $k$ brackets nothing is left.

A weight $w\in\R^2$ \emph{exposes} an exponent $v$ of a support if $v$
uniquely minimizes $\ip w\cdot$ on it. To count vertices, cut the plane
of weights into open sectors by the two rays of the line $\ip wz=0$ and
the normals to the edges of the Newton polygon of each pivot, the
polynomial used for bracketing. On each sector every pivot has one lowest
exponent $e$ for all weights, and $\ip wz$ has a fixed nonzero sign. If
$w$ in the sector exposes $v$ in the support, then in the bracket with
the pivot the term at $v+e$ has coefficient a multiple of
$q^{\det(z,v)}-q^{\det(z,e)}$, and $w$ exposes $v+e$ unless this
vanishes. It vanishes only for original exponents $v$ on the line
$e+\Z z$. On that line the fixed sign makes all weights of the sector
favor the same endpoint of the support, so at most one vertex is lost
(Lemma~\ref{lem:rolle}), much as $n$ distinct real zeros of a function
give at least $n-1$ zeros of its derivative. Hence each sector exposes at most $k$ vertices of $F$
(Lemma~\ref{lem:chain}). The pivots are sums of boundedly many products in
fewer directions, so induction on the number of directions bounds their
vertices and hence the number of sectors. A derivative would not do over
every field: in characteristic $p$, the analogous operator $X^v\mapsto
\det(z,v)X^v$ kills every term with $\det(z,v)$ divisible by $p$, while
$q^a-q^b\ne0$ for all distinct integers $a,b$.

\section{Preliminaries}

For $w,p\in\R^2$ the \emph{$w$-weight} of $p$ is $\ip wp=w_1p_1+w_2p_2$. A
point $p$ of a finite set $S\subset\Z^2$ is \emph{exposed} by $w$ if
$\ip wp<\ip wq$ for every $q\in S\setminus\{p\}$.

\begin{lemma}[{\cite[Lemma~2.1]{G}}]\label{lem:vertex}
Let $S\subset\Z^2$ be finite and $p\in S$. Then $p$ is a vertex of
$\conv S$ if and only if $p$ is exposed by some $w\in\Z^2$. The set of
$w\in\R^2$ exposing $p$ is open.
\end{lemma}

For a Laurent polynomial $f$ and a set $U\subseteq\R^2$, let
$V_U(f)$ be the set of points of $\supp f$ exposed by some $w\in U$.
Call $f$ \emph{$U$-pure with point $e$} if $f\ne0$ and every $w\in U$
exposes $e$ in $\supp f$. That is, the same exponent uniquely minimizes every
weight in $U$. A \emph{ray} is a set $\R_{>0}w$ with $w\ne0$.

\begin{lemma}\label{lem:cuts}
Let $f\ne0$ and let $\Newt(f)$ have $n$ vertices. The nonzero $w$ that
expose no point of $\supp f$ lie on at most $n$ rays, and $f$ is
$U$-pure for every connected open set $U$ that avoids these rays and
the origin.
\end{lemma}

The proofs of Lemmas~\ref{lem:vertex} and~\ref{lem:cuts} are in
Appendix~\ref{app:routine}. If $u$ is primitive then $\R u\cap\Z^2=\Z u$,
by Bézout, so a set of lattice points on a line parallel to $u$ lies in
$p+\Z u$ for each of its points $p$. Hence a collinear polynomial with at
least two terms is supported on a line parallel to a primitive vector,
unique up to sign.

\section{The shift and the bracket}\label{sec:bracket}

Fix a field $K$, a primitive $z\in\Z^2$, and a set $D'$ of primitive
vectors. Let $K'=K(q)$ be the field of rational functions in a variable
$q$, and $L'=L_{K'}\supseteq L_K$; supports, and so vertices, are the same
in $L_K$ and in $L'$. Let $\ell(p)=\det(z,p)=z_1p_2-z_2p_1$. As $\ell$ is
additive, the $K'$-linear map $S\colon L'\to L'$ with
$S(X^p)=q^{\ell(p)}X^p$ is a ring automorphism. It multiplies every term
by a nonzero scalar, so $\supp S(g)=\supp g$ and $S$ preserves weights.
Call $\beta\in L'$ \emph{$z$-constant} if $\supp\beta\subseteq\Z z$; then
$S(\beta)=\beta$. The \emph{bracket} of $g,h\in L'$ is
\[
\br gh=g\,S(h)-h\,S(g)=\det\begin{pmatrix}g&h\\S(g)&S(h)\end{pmatrix}.
\]
A \emph{$D'$-sum of size $a$} is a sum of at most $a$ products of
finitely many $D'$-factors over $K'$.

\begin{example}
For $z=(1,0)$ we have $\ell(p)=p_2$, $S(x)=x$ and $S(y)=qy$, and the
$z$-constants are the Laurent polynomials in $x$. With $G_1=1+y$ and
$G_2=1+y^2$,
\[
\br{G_1}{(1-x)G_1+xG_2}=x\,\br{G_1}{G_2}=x(1-q)\,y\,\bigl(1-(1+q)y-qy^2\bigr).
\]
\end{example}

\begin{lemma}\label{lem:bracket}
\textup{(a)} The bracket is $K'$-bilinear, $\br gg=0$, and $\br g{\beta
h}=\beta\br gh$ for $z$-constant $\beta$.
\textup{(b)} If $g$ and $h$ are $D'$-sums of sizes $a$ and $b$, then
$\br gh$ is a $D'$-sum of size $2ab$.
\end{lemma}

\begin{proof}
(a) is immediate from $S(\beta h)=\beta S(h)$. For (b), $S$ maps a
$D'$-factor to one with the same support, so $g\,S(h)$ and $h\,S(g)$ are
sums of at most $ab$ products of $D'$-factors each, and the sign is a
monomial factor.
\end{proof}

\begin{lemma}[Rolle step]\label{lem:rolle}
Let $U\subseteq\R^2$ be a set on which $\ip wz$ is nonzero and of
constant sign. Let $H\in L'$ be $U$-pure with point $e$, and $g\in L'$.
Then $|V_U(g)|\le|V_U(\br Hg)|+1$.
\end{lemma}

\begin{proof}
Let $v\in V_U(g)$ be exposed by $w\in U$, and let $cX^v$ and $bX^e$ be
the terms of $g$ and $H$ at $v$ and $e$. Every other term of $g$ or $H$ has
larger $w$-weight, and $S$ preserves weights, so the terms of $H\,S(g)$ and
of $g\,S(H)$ of least weight are $bcq^{\ell(v)}X^{v+e}$ and
$bcq^{\ell(e)}X^{v+e}$. Hence
\[
\br Hg=bc\,\bigl(q^{\ell(v)}-q^{\ell(e)}\bigr)X^{v+e}+(\text{terms of larger
$w$-weight}).
\]
If $\ell(v)\ne\ell(e)$, the coefficient is nonzero in $K(q)$, so $w$
exposes $v+e$ in $\supp\br Hg$. As $e$ does not depend on $w$, the map
$v\mapsto v+e$ is injective, and these $v$ give distinct points of
$V_U(\br Hg)$.

The remaining $v$ have $\ell(v)=\ell(e)$, so $v-e\in\R z\cap\Z^2=\Z z$.
Suppose $\ip wz>0$ on $U$; the other sign is symmetric. If $v$ and
$v-nz$ with $n\ge1$ both lie in $\supp g$, then $\ip w{v-nz}<\ip wv$ for
every $w\in U$, so no $w\in U$ exposes $v$. Hence at most one such
$v$, the point of $\supp g\cap(e+\Z z)$ least along $z$, lies in
$V_U(g)$.
\end{proof}

\begin{lemma}[The chain]\label{lem:chain}
Let $G_1,\dots,G_r\in L'$ be products of $D'$-factors, let
$\beta_1,\dots,\beta_r$ be $z$-constant, and $F=\sum_i\beta_iG_i$. There
are $b\le r$ and nonzero $H_1,\dots,H_b\in L'$, with $H_j$ a $D'$-sum of
size $N_j$, such that $|V_U(F)|\le b$ for every set $U$ on which
$\ip wz$ is nonzero and of constant sign and every $H_j$ is $U$-pure.
\end{lemma}

\begin{proof}
Set $I_1=\{1,\dots,r\}$ and $G_i^{(1)}=G_i$. Given $I_j$ and the family
$(G_i^{(j)})_{i\in I_j}$, put $g_j=\sum_{i\in I_j}\beta_iG_i^{(j)}$, so
$g_1=F$. If every $G_i^{(j)}$ is zero (or $I_j=\emptyset$), stop with
$b=j-1$; then $g_{b+1}=g_j=0$. Otherwise choose $p_j\in I_j$ with
$H_j=G_{p_j}^{(j)}\ne0$, and put $I_{j+1}=I_j\setminus\{p_j\}$ and
$G_i^{(j+1)}=\br{H_j}{G_i^{(j)}}$. By Lemma~\ref{lem:bracket}(a) and
$\br{H_j}{H_j}=0$,
\[
\br{H_j}{g_j}=\sum_{i\in I_j}\beta_i\br{H_j}{G_i^{(j)}}=g_{j+1}.
\]
As $|I_j|=r-j+1$, the process stops with $b\le r$. Each $G_i^{(1)}$ is a
$D'$-sum of size $N_1=1$, so by Lemma~\ref{lem:bracket}(b) every member of
the $j$-th family, $H_j$ included, is a $D'$-sum of size $N_j$. For $U$
as stated, Lemma~\ref{lem:rolle} gives $|V_U(g_j)|\le
|V_U(g_{j+1})|+1$ for $j\le b$, and $V_U(g_{b+1})=\emptyset$, so
$|V_U(F)|\le b$.
\end{proof}

\section{Proof of the theorems}\label{sec:proof}

By induction on $s$, $W(k,s)$ is nondecreasing in $k$ and in $s$.

\begin{proof}[Proof of Theorem~\ref{thm:dir}]
Let $F=P_1+\dots+P_k$. We argue by induction on $s$, for all fields at
once. If $s=0$, every factor is $0$ or a monomial, so $\supp F$ has at
most $k$ points.

Let $s\ge1$, pick $z\in D$ and let $D'=D\setminus\{z\}$. Dropping the zero
products lowers $k$, so let $P_1,\dots,P_r$, $r\le k$, be nonzero. A
factor $f$ of $P_i$ parallel to $z$ has $\supp f\subseteq a_f+\Z z$, so
$f=X^{a_f}\varphi_f$ with $\varphi_f$ $z$-constant. Let $\beta_i$ be the
product of these $\varphi_f$, and $G_i$ the product of the monomial
$X^{\sum a_f}$ and the other factors of $P_i$, which are $D'$-factors.
Then $P_i=\beta_iG_i$ and $F=\sum_i\beta_iG_i$ in $L'$, where $L'$ and
$K'=K(q)$ are as in Section~\ref{sec:bracket}.

Lemma~\ref{lem:chain} gives $b\le r$ and nonzero $H_1,\dots,H_b$, with
$H_j$ a $D'$-sum of size $N_j$ over the field $K'$. By the induction
hypothesis $\Newt(H_j)$ has $n_j\le W(N_j,s-1)$ vertices. Let $R$ be the
set consisting of the two rays of the line $\ip wz=0$ and, for each $j$,
the at most $n_j$ rays of Lemma~\ref{lem:cuts} for $H_j$; so $|R|\le
2+\sum_jn_j$. These rays cut $\R^2\setminus\{0\}$ into $|R|$ open angular
sectors. Each sector $U$ lies in an open half-plane bounded by the line
$\ip wz=0$, so it is convex, $\ip wz$ is nonzero and of constant sign on
it, and every $H_j$ is $U$-pure by Lemma~\ref{lem:cuts}. By
Lemma~\ref{lem:chain}, $|V_U(F)|\le b\le k$.

By Lemma~\ref{lem:vertex}, every vertex of $\Newt(F)$ is exposed by a
nonempty open set of weights, which meets some sector $U$; so it lies
in $V_U(F)$. Hence $\Newt(F)$ has at most
\[
k|R|\le k\Bigl(2+\sum_{j=1}^{k}W(N_j,s-1)\Bigr)=W(k,s)
\]
vertices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Section~2 each nonzero factor $f_{ij}$ with at least two terms lies on
a line parallel to a primitive vector, unique up to sign. Choosing one
sign for each of these at most $km$ lines through the origin gives a set
$D$ of at most $km$ primitive vectors, and every $f_{ij}$ is a
$D$-factor. Theorem~\ref{thm:dir} and the monotonicity of $W$ in $s$ give
at most $W(k,km)$ vertices.
\end{proof}

\begin{remark}\label{rem:tower}
For $k\ge3$ the bound grows very fast. From $N_{j+1}=2N_j^2$ we get
$N_j=2^{2^{j-1}-1}$, which is at least $2^j$ for $j\ge3$, and
$W(k,s)\ge W(N_k,s-1)$. Iterating, $V(k,m)=W(k,km)$ is at least a tower of
exponentials $2^{2^{\cdot^{\cdot^{2^k}}}}$ with $km$ twos. This is a
property of the formula, not a lower bound for numbers of vertices.
\end{remark}

\section{Formal verification}\label{sec:lean}

Lean checks the existence statement of Theorem~\ref{thm:main}, for the
number of exponents exposed by an integer weight: \texttt{IsVertex S p}
says that $p\in S$ and some $w\in\Z^2$ exposes $p$, and
\texttt{numVertices F} counts such points of $\supp F$; by
Lemma~\ref{lem:vertex}, proved by hand, this is the number of vertices of
$\Newt(F)$. In Lean~4~\cite{Lean4} with Mathlib~\cite{Mathlib}, the file
\texttt{Challenge.lean} imports only Mathlib, defines these and
\texttt{IsCollinear} (Appendix~\ref{app:repro}), and states:

{\small
\begin{verbatim}
def TheoremW : Prop :=
  ∃ V : ℕ → ℕ → ℕ, ∀ (K : Type) [Field K] (k m : ℕ)
    (f : Fin k → Fin m → AddMonoidAlgebra K (ℤ × ℤ)),
    (∀ i j, IsCollinear (f i j)) → numVertices (∑ i, ∏ j, f i j) ≤ V k m
\end{verbatim}
}

The function $V$ is chosen before the field, the degrees and the
coefficients, as in Theorem~\ref{thm:main}, and $f_{ij}$ is collinear when
\texttt{IsCollinear (f i j)} holds. The file \texttt{Checks.lean} proves
\texttt{Challenge.theoremW : TheoremW}, checks that the proof uses only
the standard axioms of Lean and Mathlib, and checks that
its definitions agree with those of the development
(Appendix~\ref{app:repro}). The formal proof follows
Sections~\ref{sec:bracket} and~\ref{sec:proof} with two differences: its
coefficients lie in the domain $K[q^{\pm1}]$ instead of the field $K(q)$,
and instead of sectors it groups the exposing weights by the pivot
exponents they minimize, in turn, and bounds how many distinct support
points those weights expose. This gives a different explicit bound
(Appendix~\ref{app:repro}); the bound $W(k,km)$ of Theorem~\ref{thm:main}
is proved by hand. An export of the development was also checked by an
independent Lean kernel, which accepted it (Appendix~\ref{app:repro}).

\begin{appendices}
\section{Two routine proofs}\label{app:routine}

\begin{proof}[Proof of Lemma~\ref{lem:vertex}]
The set of exposing $w$ is defined by finitely many strict linear
inequalities, so it is open. If $S=\{p\}$, then $p$ is a vertex and every
$w$ exposes it. Let $S$ have another point. If $w$ exposes $p$, then every
point of $\conv(S\setminus\{p\})$ has larger $w$-weight than $p$, so $p$ is
not a convex combination of other points of $S$, and $p$ is a vertex.
Conversely, if $p$ is a vertex, then $p\notin\conv(S\setminus\{p\})$, a
nonempty compact convex set, and strict separation gives a real $w$
exposing $p$. The exposing set is open and nonempty, so it contains a
rational vector, and a positive multiple of it lies in~$\Z^2$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:cuts}]
Let $Q=\Newt(f)$. For $w\ne0$ the points of $Q$ of least $w$-weight form a
vertex or an edge of $Q$, and the points of $\supp f$ of least weight are
those on it. If it is a vertex, which lies in $\supp f$, then $w$ exposes
it. If $n\ge3$ and it is an edge, then $w$ is orthogonal to the edge and
points into $Q$, so the $n$ edges give one ray each. If $n=2$, a weight
ties the two endpoints of the segment $Q$ exactly when it is orthogonal
to $Q$, which gives two rays. If $n=1$, no $w$ fails. Let $U$ be
connected, open and avoid these rays and $0$. Each $w\in U$ exposes a
vertex $e(w)$, and by Lemma~\ref{lem:vertex} the set of $w$ exposing a
given vertex is open, so $e$ is locally constant on $U$, hence constant.
\end{proof}

\section{Reproducing the Lean build}\label{app:repro}
The development is pinned to Lean 4.34.0 and Mathlib commit
\[\texttt{5ed2965256430c3649e86755f9576b54eca72435};\]
the pins are in the files \texttt{lean-toolchain} and
\texttt{lake-manifest.json}. Laurent polynomials over $K$ are
\texttt{AddMonoidAlgebra K (ℤ × ℤ)}, and \texttt{Challenge.lean} defines:
\begin{Verbatim}[fontsize=\small]
def IsVertex (S : Finset (ℤ × ℤ)) (p : ℤ × ℤ) : Prop :=
  p ∈ S ∧ ∃ w : ℤ × ℤ, ∀ q ∈ S, q ≠ p →
    w.1 * p.1 + w.2 * p.2 < w.1 * q.1 + w.2 * q.2
noncomputable def numVertices (F : AddMonoidAlgebra K (ℤ × ℤ)) : ℕ :=
  (F.coeff.support.filter (IsVertex F.coeff.support)).card
def IsCollinear (f : AddMonoidAlgebra K (ℤ × ℤ)) : Prop :=
  ∃ a d : ℤ × ℤ, ∀ p ∈ f.coeff.support, ∃ k : ℤ, p = a + k • d
\end{Verbatim}
Here \texttt{F.coeff.support} is $\supp F$, and the fields are those in
Lean's universe \texttt{Type}. The proof reuses, unchanged, the
definitions of~\cite{G} and its lemma giving every vertex an exposing
integer weight that avoids finitely many lines.

The Lean files are in the folder
\texttt{results/collinear-newton-many-products/lean} of the GitHub
repository \texttt{6/clank-lab} at the tag
\texttt{collinear-newton-many-products-v1}, which publishes this paper.
With \href{https://github.com/leanprover/elan}{elan} installed, run there:
\begin{Verbatim}[fontsize=\small]
lake exe cache get
lake build
\end{Verbatim}
The first command downloads Mathlib's compiled library; the build then
takes a few minutes and about 8~GB of memory. It checks
\texttt{Challenge.lean} and \texttt{Checks.lean}, which proves
\texttt{Challenge.theoremW} from \texttt{TauNewton.claimW} and checks with
\texttt{\#guard\_msgs} that it uses only the axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

The witness of the formal proof is $B_{km}(k)$, where $B_0(a)=a$,
$B_{s+1}(a)=\max(a,2C_s(a,1))$, $C_s(0,a)=0$ and
$C_s(r+1,a)=\max(1,B_s(a))\,(C_s(r,2a^2)+1)$. It differs from $W(k,km)$:
for $k=m=1$ it is $B_1(1)=2$, while $W(1,1)=3$.

The independent check exported \texttt{TauNewton.claimW} and its
dependencies with
\href{https://github.com/leanprover/lean4export}{lean4export} (tag
\texttt{v4.34.0}) and replayed the export with the kernel checker
\href{https://github.com/ammkrn/nanoda_lib}{nanoda\_lib} (commit
\texttt{90b9055e}, version 0.4.33), permitting only the three axioms
above; it reported no type-checker errors. The file \texttt{README.md} in
the folder \texttt{lean} gives the exact revisions and settings. The build
commands above do not run this replay.

\section{More on the background}\label{app:background}

\textbf{Grids.} Let $M_m(t)$ be the largest number of points of a
convexly independent subset (a set all of whose points are vertices of its
convex hull) of a Minkowski sum of $m$ sets of $t$ points. Koiran et al.\
show that ``For all $m$ and infinitely many values of $t$ we have:
$M_m(t)\ge t^{m/3}-1$''~\cite[Proposition~1]{KPTT}, using the grids of
their Example~3: for $b\ge2$, the sets
$P_j=\{(b^{2j}i,b^jl):0\le i\le b^2-1,\ 0\le l\le b-1\}$ for $0\le j<m$
have Minkowski sum the grid $\{0,\dots,b^{2m}-1\}\times\{0,\dots,b^m-1\}$.
Each $P_j$ is the support of a product of two collinear polynomials, so
supports of products of $2m$ collinear polynomials with at most $b^2$
terms each can contain convexly independent sets of size at least
$b^m-1$. Their upper bounds use the theorem of Eisenbrand, Pach, Rothvoß
and Sopher~\cite[Theorem~1]{EPRS} on convexly independent subsets of
Minkowski sums.

\textbf{Root valuations.} Let $f=\sum c_iz^{a_i}$ be a nonzero univariate
polynomial, with distinct exponents $a_i$ and all $c_i\ne0$, over a field
with a real-valued non-Archimedean valuation $v$ (an additive map from
the nonzero elements to $\R$). Its valued Newton polygon is the convex
hull of the points $(a_i,v(c_i))$, and the
valuations of the nonzero roots of $f$ in an algebraic closure, with an
extension of $v$, are the negatives of the slopes of its lower edges; over
$\mathbb C_p$ this is~\cite[Definition~1.19 and Lemma~1.21]{KPR}. Koiran,
Portier and Rojas~\cite[Corollary~1.5]{KPR} prove that if
$f=\prod_{i=1}^{m}(\alpha_i+\beta_iz)^{\gamma_i}+\prod_{i=1}^{m'}(\alpha'_i+\beta'_iz)^{\gamma'_i}$
over $\mathbb C_p$, with nonnegative integer exponents (the source
allows integer exponents), is not identically zero and
the lower hulls of the $p$-adic Newton polygons of the two products have
no common vertices, then the nonzero roots of $f$ have at most $m+m'$
distinct valuations, and that this bound is tight. In unrefereed notes
written with AI assistance, Tulsyan works over the completed algebraic
closure $\mathbb K$ of $k(u)((\tau))$ with $\operatorname{char}k=0$ and
considers
$Q=c\prod_{j\le m}f_j^{a_j}-c'\prod_{j\le m}h_j^{b_j}\ne0$, with
$c,c'\in\mathbb K^\times$, integers $a_j,b_j$, and nonzero polynomials
$f_j,h_j\in\mathbb K[y]$ with at most $t$ terms each; $\mathbb K$ carries
the real-valued $\tau$-adic valuation. There the division and
differentiation step is controlled by a non-Archimedean Rolle
step~\cite[Lemma~R]{Tulsyan}, and the iteration for any number of
products is sketched~\cite[Theorem~kT]{Tulsyan}. Tulsyan's referee
note~\cite[Sections~0 and~3]{TulsyanReview} checks Lemma~R and the
two-product Theorem~2T, labels Theorem~kT an unverified sketch, and
corrects Theorem~2T~\cite[Section~3.2]{TulsyanReview}. If all $a_j,b_j\ge0$, then $Q$ is a polynomial, and the
negatives of its lower slopes take at most $2m\,t^{2m}+4m(t-1)+1$ values.
For arbitrary integer exponents the note first clears denominators: with
$D=\prod_{a_j<0}f_j^{-a_j}\prod_{b_j<0}h_j^{-b_j}$, the polynomial
$\tilde Q=DQ$ is again a difference of $c$ and $c'$ times products of
nonnegative powers of the $f_j$ and $h_j$, and the same proof bounds the
number of distinct negatives of lower slopes of $\tilde Q$ by
$2m\,t^{2m}+7m(t-1)+2$.
\end{appendices}

\end{document}